\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.2in,textheight=9.0in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A ZFC Counterexample to Taylor's Conjecture on Finite Subgraphs},pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},pdfsubject={Infinite graphs and chromatic number}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\cc}{\mathfrak c}
\newcommand{\Age}{\operatorname{Age}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\cat}{\mathbin{{}^\frown}}

\newcommand{\sub}{\subseteq}
\title[Taylor's conjecture on finite subgraphs]{A ZFC counterexample to Taylor's conjecture on finite subgraphs}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 10, 2026}
\thanks{\textit{E-mail addresses.} \href{mailto:howew@purdue.edu}{\texttt{howew@purdue.edu}} (W. Howe), \href{mailto:huffma97@purdue.edu}{\texttt{huffma97@purdue.edu}} (G. Huffman), \href{mailto:jenwin@purdue.edu}{\texttt{jenwin@purdue.edu}} (J. Kohlmeyer), \href{mailto:kruerl@purdue.edu}{\texttt{kruerl@purdue.edu}} (L. Kruer).}
\begin{document}
\begin{abstract}
We construct, in ZFC, a graph $G$ of chromatic number $\aleph_1$ such that every graph whose finite ordinary subgraphs embed into $G$ has chromatic number at most $2^{\aleph_0}$. Taking the target chromatic number to be $(2^{\aleph_0})^+$ gives a negative answer to Taylor's conjecture on finite subgraphs. The construction uses hereditarily countable vertex data, finite coordinate inequalities, and a countable-closure reflection argument. A compactness argument transfers the resulting finite coloring properties to the entire finite age of $G$.
\end{abstract}
\maketitle

\section{Introduction}
All graphs in this paper are simple and undirected. An embedding of a graph $F$ into a graph $G$ is an injective map on vertices that preserves adjacency. Write $\Age(G)$ for the class of finite graphs that embed into $G$, up to isomorphism. The chromatic number $\chi(G)$ is the least cardinality of a set admitting a proper coloring of $G$.

A conjecture of Walter Taylor, recorded by Erd\H{o}s \cite{erdos}, asks whether every graph $G$ with $\chi(G)=\aleph_1$ has the following property. For every cardinal $\kappa$, there is a graph $H$ with
\begin{equation}\label{eq:taylor}
\chi(H)=\kappa
\qquad\text{and}\qquad
\Age(H)\sub\Age(G).
\end{equation}
Komj\'ath and Shelah \cite{komjath-shelah} proved that a negative answer is consistent with ZFC. The theorem below gives a counterexample in ZFC itself. Throughout, put $\cc=2^{\aleph_0}$.

\begin{theorem}\label{thm:main}
There is a graph $G$ with $\chi(G)=\aleph_1$ such that, for every graph $H$,
\begin{equation}\label{eq:main-bound}
\Age(H)\sub\Age(G)\quad\Longrightarrow\quad\chi(H)\le\cc.
\end{equation}
Consequently, \eqref{eq:taylor} fails for this $G$ and $\kappa=\cc^+$.
\end{theorem}

The host construction is based on Lambie-Hanson's work on the growth of chromatic numbers of finite subgraphs \cite{lh-paper}, in particular his construction using hereditarily countable structures \cite{lh-talk}. We give the construction and all the properties needed for \eqref{eq:main-bound}. The argument uses one chosen predecessor at each natural-number label and increasing bounds on the lengths of odd closed walks in the label tails.

We use $\N=\{0,1,2,\ldots\}$. A closed walk of length $\ell$ is a sequence $v_0,v_1,\ldots,v_\ell=v_0$ with consecutive vertices adjacent. Vertices may repeat. A coloring makes a walk monochromatic when all its vertices receive the same color. We work throughout in ZFC.

\section{A compactness criterion for the finite age}

\begin{proposition}\label{prop:compactness}
Suppose that, for each $j\in\N$, a graph $G$ admits a coloring $a_j$ into a finite nonempty set $A_j$ such that no odd closed walk of length at most $2j+3$ is monochromatic under $a_j$. If $\Age(H)\sub\Age(G)$, then $\chi(H)\le\cc$.
\end{proposition}

\begin{proof}
Fix $j$. Give $A_j$ the discrete topology and consider the compact space
\[
X_j=A_j^{V(H)}.
\]
For every odd closed walk $Q$ of $H$ of length at most $2j+3$, let $U_Q$ be the set of colorings in $X_j$ that make $Q$ nonmonochromatic. Each $U_Q$ is clopen because membership depends on finitely many coordinates.

A finite collection of these conditions involves a finite set $S\sub V(H)$. The finite graph $H[S]$ embeds into $G$. Pulling back $a_j$ along such an embedding colors $S$ and satisfies every condition in the collection. Indeed, an adjacency-preserving map sends each of the specified closed walks to a closed walk of the same length. Extend the coloring arbitrarily to the other vertices of $H$. Thus the sets $U_Q$ have the finite intersection property. Compactness gives a coloring
\[
b_j\colon V(H)\longrightarrow A_j
\]
for which no odd closed walk of length at most $2j+3$ is monochromatic. This is the usual finite-color compactness principle underlying the de Bruijn--Erd\H{o}s theorem \cite{debruijn-erdos}.

Choose such a $b_j$ for every $j$ and set
\[
b(v)=\seq{b_j(v):j\in\N}.
\]
Every fiber of $b$ induces a graph with no odd closed walk. Otherwise a walk of odd length $\ell$ in a fiber would be monochromatic under $b_j$ for any $j$ with $\ell\le2j+3$.

A graph with no odd closed walk is bipartite. To see this, choose a root in each connected component and color a vertex by the parity of a path from the root. Two such paths have the same parity, since concatenating one with the reverse of the other gives a closed walk, which must have even length. Adjacent vertices have opposite parity. Choose a binary coloring on each fiber of $b$, and denote the resulting bit at $v$ by $\varepsilon(v)$.

The map $v\mapsto(b(v),\varepsilon(v))$ is a proper coloring of $H$. Its color set has cardinality at most $\cc$. In fact, each finite $A_j$ embeds into $\N$, so
\[
\left|\left(\prod_{j\in\N}A_j\right)\times\{0,1\}\right|
\le |\N^{\N}\times\{0,1\}|=\cc.
\]
\end{proof}

\section{A finite coordinate obstruction}
For a positive integer $s$, define
\begin{equation}\label{eq:width}
B_s=(2s+1)(s+1),\qquad n_s=2B_s+2s+3=4(s+1)^2+1.
\end{equation}
If $a$ and $b$ are strictly increasing $n_s$-tuples of ordinals, write $a\mathrel{R_s}b$ when, for every integer $i$ with $s+1\le i\le n_s-s-2$,
\begin{equation}\label{eq:coordinate}
a(i)<b(i-s)
\qquad\text{and}\qquad
b(i)<a(i+s+1).
\end{equation}
These are coordinate inequalities supplied by the usual Specker disjoint types. The proof below uses the inequalities directly.

\begin{lemma}\label{lem:odd-walk}
Suppose that $a_0,a_1,\ldots,a_\ell=a_0$ are strictly increasing $n_s$-tuples of ordinals and, for every $t<\ell$, either $a_t\mathrel{R_s}a_{t+1}$ or $a_{t+1}\mathrel{R_s}a_t$. If $\ell$ is odd, then $\ell>2s+1$.
\end{lemma}

\begin{proof}
Suppose that $\ell\le2s+1$. Choose one of the two available orientations for each step. Reversing the walk if necessary, arrange that the number $u$ of forward steps exceeds the number $d$ of reverse steps. This is possible because $u+d=\ell$ is odd. In particular, $d\le s$.

Start at index $i_0=B_s+s+1$. At a forward step decrease the index by $s$, and at a reverse step increase it by $s+1$. Thus
\[
i_{t+1}=\begin{cases}
i_t-s,&a_t\mathrel{R_s}a_{t+1}\text{ is the chosen orientation},\\
i_t+s+1,&a_{t+1}\mathrel{R_s}a_t\text{ is the chosen orientation}.
\end{cases}
\]
At most $\ell$ changes occur, each of absolute value at most $s+1$. Since $\ell(s+1)\le B_s$, every index lies in
\[
[s+1,\,2B_s+s+1]=[s+1,\,n_s-s-2].
\]
The corresponding inequality in \eqref{eq:coordinate} therefore applies at every step and gives
\[
a_0(i_0)<a_1(i_1)<\cdots<a_\ell(i_\ell).
\]
On the other hand,
\[
i_\ell-i_0=-su+(s+1)d=-s(u-d)+d\le-s+d\le0.
\]
As $a_\ell=a_0$ is increasing, $a_\ell(i_\ell)\le a_0(i_0)$, a contradiction.
\end{proof}

For later use put
\begin{equation}\label{eq:blocks}
s_j=j+1,\qquad n_j=n_{s_j},\qquad
b_0=0,\qquad b_{j+1}=b_j+n_j.
\end{equation}
The $j$th block of an increasing sequence $C\colon\N\to\omega_1$ is the tuple
\[
C[j]=\seq{C(b_j+i):0\le i<n_j}.
\]

\section{The host graph}

\subsection{Vertex data}
Let $\HH=H(\aleph_1)$ be the set of hereditarily countable sets. We use the von Neumann representation of ordinals and fix the Kuratowski encoding of ordered pairs. A vertex is a quadruple
\begin{equation}\label{eq:vertex}
v=\seq{M_v,\delta_v,h_v,C_v}
\end{equation}
with the following properties.
\begin{enumerate}
\item $M_v\in\HH$ is transitive and $M_v\cap\omega_1=\delta_v$, where $\delta_v$ is a nonzero limit ordinal.
\item $h_v\colon M_v\to\N$ is a function.
\item $C_v\colon\N\to\delta_v$ is strictly increasing and cofinal in $\delta_v$.
\end{enumerate}
Let $V$ be the set of all such vertices. Each vertex is identified with the code
\[
\seq{M_v,\seq{\delta_v,\seq{h_v,C_v}}},
\]
where functions are represented by their graphs. This code is hereditarily countable, and distinct vertex data have distinct codes. We consequently regard $V$ as a subset of $\HH$.

Every member of $\HH$ has countable rank. This follows by well-founded induction from
\[
\rk(x)=\sup\{\rk(y)+1:y\in x\}
\]
and the fact that a countable supremum of countable ordinals is countable. In particular, $\HH$ is a set, contained in the cumulative-hierarchy level $V_{\omega_1}$. The coding also gives
\begin{equation}\label{eq:rank}
\rk(M_v)<\rk(v)<\omega_1.
\end{equation}
For vertices $u,v$, write $u\prec v$ when $u\in M_v$. Then
\begin{equation}\label{eq:precedes}
u\prec v\quad\Longrightarrow\quad \rk(u)<\rk(M_v)<\rk(v).
\end{equation}

\subsection{Edges and their layers}
For $v\in V$ and $k\in\N$, a vertex $u$ is \emph{eligible at $(v,k)$} if
\begin{equation}\label{eq:eligible}
u\in M_v,\qquad h_v(u)=k,\qquad
C_u[j]\mathrel{R_{s_j}}C_v[j]\quad(0\le j\le k).
\end{equation}
When an eligible vertex exists, choose one and denote it by $p_k(v)$. Put
\[
E_k=\bigl\{\{v,p_k(v)\}:v\in V\text{ and }p_k(v)\text{ is defined}\bigr\},
\qquad E=\bigcup_{k\in\N}E_k,
\]
and let $G=(V,E)$. Formula \eqref{eq:precedes} excludes loops and shows that rank is a proper coloring of $G$. Hence
\begin{equation}\label{eq:upper}
\chi(G)\le\aleph_1.
\end{equation}

\begin{lemma}\label{lem:layers}
For every $k$, the graph $(V,E_k)$ is a forest. For every $j$, the graph
\[
G_{\ge j}=\left(V,\bigcup_{k\ge j}E_k\right)
\]
has no odd closed walk of length at most $2j+3$.
\end{lemma}

\begin{proof}
A finite cycle in $(V,E_k)$ would have a vertex $v$ of maximum rank. Its two neighbors on the cycle have smaller rank, so each must be $p_k(v)$. This contradicts their distinctness. Thus $(V,E_k)$ is a forest and admits a proper binary coloring.

For the second assertion, map a vertex $v$ to the increasing tuple $C_v[j]$. An edge in $G_{\ge j}$ has a label $k\ge j$. Its two image tuples satisfy $R_{s_j}$ in one of the two orientations by \eqref{eq:eligible}. An odd closed walk of length at most $2j+3=2s_j+1$ would therefore contradict Lemma~\ref{lem:odd-walk}. The images of its vertices may repeat, which is allowed in that lemma.
\end{proof}

Choose a binary coloring $c_k$ of $(V,E_k)$ for each $k$. For $j\in\N$, let
\begin{equation}\label{eq:finite-coloring}
a_j(v)=\seq{c_0(v),\ldots,c_{j-1}(v)}\in\{0,1\}^{j}.
\end{equation}
Every edge whose endpoints have the same $a_j$-value belongs to the tail $G_{\ge j}$. Lemma~\ref{lem:layers} implies that no odd closed walk of length at most $2j+3$ is monochromatic under $a_j$.

\section{Countable closures and reflection}
We prove that $G$ admits no coloring into $\N$. The countable closures below supply the reflection argument for the construction.

\begin{lemma}\label{lem:closure}
Let $X$ be a set and let $\mathcal F$ be a countable collection of functions, each of the form $X^r\to X$ for some finite $r$. Every countable subset of $X$ is contained in a countable subset closed under every member of $\mathcal F$.
\end{lemma}

\begin{proof}
Starting with the given countable set $A_0$, let $A_{m+1}$ contain $A_m$ and all values of functions in $\mathcal F$ on tuples from $A_m$. Each $A_m$ is countable. The union $A=\bigcup_{m<\omega}A_m$ is countable and closed, since every finite tuple from $A$ is contained in some $A_m$.
\end{proof}

Fix an arbitrary function $f\colon V\to\N$. The functions used for closure will depend on $f$. For a finite sequence $\bar\alpha$ of countable ordinals and $k,r\in\N$, define predicates $P_r^k(\bar\alpha)$ recursively. The predicate $P_0^k(\bar\alpha)$ means that some $v\in V$ satisfies
\[
f(v)=k\qquad\text{and}\qquad
C_v(i)=\alpha_i\quad(i<|\bar\alpha|).
\]
For $r\ge0$, let
\begin{equation}\label{eq:prefix-recursion}
P_{r+1}^k(\bar\alpha)
\quad\Longleftrightarrow\quad
\forall\beta<\omega_1\ \exists\gamma>\beta\
P_r^k(\bar\alpha\cat\seq{\gamma}).
\end{equation}
Here and below the quantified ordinals are less than $\omega_1$.

For every $k,r$ and finite $\bar\alpha$, choose the following values, using zero as a default whenever the specified choice is unavailable.
\begin{enumerate}
\item If $P_{r+1}^k(\bar\alpha)$ fails, choose a bound $B_{k,r}(\bar\alpha)<\omega_1$ such that
\begin{equation}\label{eq:bound}
\gamma>B_{k,r}(\bar\alpha)
\quad\Longrightarrow\quad
\neg P_r^k(\bar\alpha\cat\seq{\gamma}).
\end{equation}
\item Whenever a witness exists above $\beta$, choose $W_{k,r}(\bar\alpha,\beta)>\beta$ satisfying
\[
P_r^k\bigl(\bar\alpha\cat\seq{W_{k,r}(\bar\alpha,\beta)}\bigr).
\]
\item If $P_0^k(\bar\alpha)$ holds, choose a vertex $S_k(\bar\alpha)$ witnessing it.
\end{enumerate}
The vertex in the third item is represented by its code in $\HH$.

These choices yield countably many finitary functions on $\HH$. For precision, for each possible input length take the corresponding function, and decode an arbitrary input $x\in\HH$ as the countable ordinal $\rk(x)$. For an ordinal input $\alpha$, this decoding returns $\alpha$. Ordinal outputs and vertex codes belong to $\HH$.

Include also the following functions in the closure family. For each $x\in\HH$, fix a sequence $e_n(x)$ whose range contains every member of $x$ and whose values lie in $x\cup\{\varnothing\}$. Include all functions $e_n$, the constant $\varnothing$, and the function
\[
x\longmapsto\rk(x)+1,
\]
with its ordinal value regarded as an element of $\HH$.

\begin{lemma}\label{lem:models}
There are increasing countable subsets $M_i\sub\HH$ for $i<\omega$, closed under all the chosen functions, such that, on writing
\[
\delta_i=M_i\cap\omega_1,
\]
each $M_i$ is transitive, each $\delta_i$ is a nonzero countable limit ordinal, and
\begin{equation}\label{eq:height-chain}
\delta_i\in M_{i+1},\qquad \delta_i<\delta_{i+1}.
\end{equation}
The union $M_\infty=\bigcup_iM_i$ is closed and transitive, belongs to $\HH$, and satisfies
\[
M_\infty\cap\omega_1=\delta_\infty=\sup_i\delta_i.
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:closure} to obtain $M_0$ containing $\varnothing$. Closure under the functions $e_n$ makes $M_0$ transitive. Its ordinals form an initial segment of $\omega_1$. Closure under $x\mapsto\rk(x)+1$ makes that segment closed under successors, and it contains all finite ordinals. Since $M_0$ is countable, its ordinal part is a nonzero countable limit ordinal $\delta_0$.

Having constructed $M_i$, apply Lemma~\ref{lem:closure} to $M_i\cup\{\delta_i\}$ to obtain $M_{i+1}$. The same argument gives transitivity and the required properties of its ordinal part. Inclusion of $\delta_i$ gives \eqref{eq:height-chain}.

The union is countable and transitive. Every finite tuple from it lies in one stage, so it is closed under the chosen functions. A countable transitive set of hereditarily countable sets is hereditarily countable. Its ordinal part is the union of the $\delta_i$, which is their supremum.
\end{proof}

Define $C_\tau(i)=\delta_i$, and define $h_\tau$ on $M_\infty$ by
\begin{equation}\label{eq:memory}
h_\tau(x)=\begin{cases}
f(v),&x\text{ is the code of a vertex }v\in V,\\
0,&\text{otherwise}.
\end{cases}
\end{equation}
Uniqueness of the vertex code makes this definition unambiguous. Lemma~\ref{lem:models} shows that
\begin{equation}\label{eq:diagonal}
\tau=\seq{M_\infty,\delta_\infty,h_\tau,C_\tau}
\end{equation}
is a vertex of $G$. Put $k=f(\tau)$.

\begin{lemma}\label{lem:reflection}
For every $r,i\in\N$,
\begin{equation}\label{eq:reflection}
P_r^k\bigl(\seq{\delta_0,\ldots,\delta_{i-1}}\bigr)
\end{equation}
holds. In particular, $P_r^k(\varnothing)$ holds for every $r$.
\end{lemma}

\begin{proof}
Induct on $r$, simultaneously for all $i$. For $r=0$, the vertex $\tau$ witnesses \eqref{eq:reflection}.

Suppose the statement holds for $r$, and put $\bar\delta_i=\seq{\delta_0,\ldots,\delta_{i-1}}$. The induction hypothesis at $i+1$ gives
\[
P_r^k(\bar\delta_i\cat\seq{\delta_i}).
\]
If $P_{r+1}^k(\bar\delta_i)$ failed, the chosen bound $B_{k,r}(\bar\delta_i)$ would belong to $M_i$. Indeed, every entry $\delta_j$ with $j<i$ belongs to $M_i$ by \eqref{eq:height-chain}, and $M_i$ is closed under the bound function. As the bound is an ordinal, it is less than $\delta_i$. Equation~\eqref{eq:bound} would then exclude the displayed instance of $P_r^k$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:gaps}
Let $N\in\N$, and let $(g_t)_{t<N}$ be a nondecreasing sequence of natural numbers. There is a vertex $v\in M_\infty\cap V$ with $f(v)=k$ such that, for every $t<N$,
\begin{equation}\label{eq:gaps}
C_v(t)<\delta_{g_t},
\qquad
 g_t>0\ \Longrightarrow\ \delta_{g_t-1}<C_v(t).
\end{equation}
\end{lemma}

\begin{proof}
Starting with $P_N^k(\varnothing)$, construct countable ordinals $\gamma_0,\ldots,\gamma_{N-1}$. At stage $t$, retain
\[
P_{N-t}^k\bigl(\seq{\gamma_0,\ldots,\gamma_{t-1}}\bigr).
\]
Set $\beta_t=0$ if $g_t=0$, and $\beta_t=\delta_{g_t-1}$ otherwise. The ordinal $\beta_t$ belongs to $M_{g_t}$. Every previously chosen $\gamma_j$ belongs to $M_{g_j}\sub M_{g_t}$. Closure under the witness function permits the choice
\[
\gamma_t=W_{k,N-t-1}\bigl(\seq{\gamma_0,\ldots,\gamma_{t-1}},\beta_t\bigr)
\in M_{g_t}.
\]
It satisfies $\gamma_t>\beta_t$ and preserves the displayed predicate with $t+1$ in place of $t$. Since $\gamma_t$ is an ordinal in $M_{g_t}$, it is less than $\delta_{g_t}$.

At the end, $P_0^k(\seq{\gamma_0,\ldots,\gamma_{N-1}})$ holds. Closure of $M_\infty$ under the vertex-selection function gives a witnessing vertex $v\in M_\infty$. Its first $N$ ladder entries are the $\gamma_t$, so it satisfies \eqref{eq:gaps}.
\end{proof}

\section{The chromatic number and the conclusion}

\begin{proposition}\label{prop:uncountable}
The graph $G$ has chromatic number $\aleph_1$.
\end{proposition}

\begin{proof}
The upper bound is \eqref{eq:upper}. Suppose that $f\colon V\to\N$ is a proper coloring, and construct the sets $M_i$, the vertex $\tau$, and the color $k=f(\tau)$ as above. Set $N=b_{k+1}$. For $0\le j\le k$ and $0\le i<n_j$, prescribe
\begin{equation}\label{eq:gap-pattern}
g_{b_j+i}=b_j+\max\{i-s_j,0\}.
\end{equation}
This sequence is nondecreasing within every block. Its values in the $j$th block are at least $b_j$ and strictly less than $b_{j+1}$, so it is nondecreasing across the blocks as well.

Apply Lemma~\ref{lem:gaps} to obtain $v\in M_\infty\cap V$ of color $k$. Fix $j\le k$ and $s_j+1\le i\le n_j-s_j-2$. The upper inequality in \eqref{eq:gaps} and \eqref{eq:gap-pattern} give
\[
C_v(b_j+i)<\delta_{b_j+i-s_j}=C_\tau(b_j+i-s_j).
\]
Apply the lower inequality in \eqref{eq:gaps} at the coordinate $b_j+i+s_j+1$. Its prescribed gap index is $b_j+i+1>0$, so
\[
C_\tau(b_j+i)=\delta_{b_j+i}<C_v(b_j+i+s_j+1).
\]
Thus $C_v[j]\mathrel{R_{s_j}}C_\tau[j]$ for every $j\le k$. Since $v\in M_\infty=M_\tau$ and $h_\tau(v)=f(v)=k$, the vertex $v$ is eligible at $(\tau,k)$.

The chosen predecessor $u=p_k(\tau)$ therefore exists. Its eligibility gives $h_\tau(u)=k$, and \eqref{eq:memory} gives $f(u)=k=f(\tau)$. But $\{u,\tau\}\in E_k$, contradicting properness of $f$. Hence $G$ has no countable coloring, and \eqref{eq:upper} yields $\chi(G)=\aleph_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:uncountable} gives $\chi(G)=\aleph_1$. The finite colorings in \eqref{eq:finite-coloring} satisfy the hypotheses of Proposition~\ref{prop:compactness}, so every $H$ with $\Age(H)\sub\Age(G)$ has $\chi(H)\le\cc$. Such an $H$ cannot have chromatic number $\cc^+$. This proves both assertions.
\end{proof}

\subsection*{Acknowledgment}
The authors acknowledge assistance from OpenAI's ChatGPT in the development and checking of the argument and in preparing the exposition.

\end{document}